\documentclass[reqno,12pt]{amsart}
\usepackage[margin=1.1in, footskip=1cm]{geometry}
\usepackage{amsmath, amsthm, amssymb, booktabs}
\usepackage{mathrsfs}
\usepackage{url}
\usepackage[usenames,dvipsnames]{color}
\pdfpagewidth=\paperwidth
\pdfpageheight=\paperheight

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{proposition}[theorem]{Proposition}

\begin{document}
\relpenalty=10000
\binoppenalty=10000
\title[Bombieri--Lang and Waring's problem]{Bombieri--Lang, Hypothesis $K^*$, and Waring's problem}
\author[M. Davidson]{Morley Davidson}
\address{Dept.~of Mathematical Sciences, Kent State University, Kent, OH 44242, USA}
\email{mdavidso@kent.edu}
\author[T. D. Wooley]{Trevor D. Wooley}
\address{Dept.~of Mathematics, Purdue University, 150 N. University Street, West
Lafayette, IN 47907-2067, USA}
\email{twooley@purdue.edu}
\date{}

\begin{abstract}
We show that the equation $x_1^k+\dots+x_k^k=y_1^k+\dots+y_k^k$ has $O(P^{k+2/d})$ solutions in positive integers $x_i$ and $y_i$ not exceeding $P$, for every integer $d\geqslant 2$. In the exponent $k+2/d$, the term $k$ is best possible, because the diagonal solutions, in which $x_i=y_i$ for every $i$, already number $\lfloor P\rfloor^k$; the term $2/d$ is the loss incurred by an auxiliary substitution of degree $d$. Since $d$ may be taken arbitrarily large, the number of solutions is $O(P^{k+\varepsilon})$ for every $\varepsilon>0$, which is Hypothesis $K^*$. Hence $G(k)\leqslant 2k+1$ when $k\geqslant 3$ is not a power of two, and $G(k)=4k$ when $k\geqslant 4$ is a power of two; in particular $G(8)=32$. We also show that, off a fixed hypersurface depending on $\varepsilon$, the number of representations of $n$ as a sum of $k$ positive $k$-th powers is $O(n^\varepsilon)$. The proof lifts a block of $k$ variables, by a substitution of degree $d$ in $dk-2$ new variables, to a family of hypersurfaces of general type with canonical singularities. It then applies the weak Bombieri--Lang conjecture over $\mathbb{Q}$ uniformly in the family, and averages over integral translations. That conjecture follows from a theorem in a manuscript that OpenAI released on 12 December 2026.
\end{abstract}

\maketitle

\section{Introduction}\label{s:intro}

Write $e(z)=\exp(2\pi iz)$, and put
\[
f_k(\alpha;P)=\sum_{1\leqslant x\leqslant P}e(\alpha x^k)\quad\text{and}\quad M_k(P)=\int_0^1|f_k(\alpha;P)|^{2k}\,\mathrm{d}\alpha .
\]
By orthogonality, the mean value $M_k(P)$ is the number of solutions of
\begin{equation}\label{equal-sums}
x_1^k+\dots+x_k^k=y_1^k+\dots+y_k^k\qquad (1\leqslant x_i,y_i\leqslant P).
\end{equation}
Let $r_{s,k}(n)$ denote the number of ordered representations of $n$ as the sum of $s$ positive $k$-th powers, and put $E_k(X)=\sum_{n\leqslant X}r_{k,k}(n)^2$. A representation of a number not exceeding $P^k$ has all of its roots at most $P$, while a sum of $k$ powers from the box is at most $kP^k$. Hence
\begin{equation}\label{EM}
E_k(P^k)\leqslant M_k(P)\leqslant E_k(kP^k).
\end{equation}
Hypothesis $K^*$ is the assertion that $E_k(X)\ll_{k,\varepsilon}X^{1+\varepsilon}$ for each $\varepsilon>0$.

The pointwise Hypothesis $K$ of Hardy and Littlewood \cite{HL1925}, namely $r_{k,k}(n)\ll_{k,\varepsilon}n^\varepsilon$, is false for $k=3$ by Mahler's identity \cite{Mah1936}. Erd\H{o}s observed that the averaged form $K^*$ suffices for applications to Waring's problem \cite[(60)]{Erd1965}; see \cite[\S17]{VW2002} for the precise implication. Hooley \cite{Hoo1997} and Heath-Brown \cite{HB1998} established $K^*$ for cubes under hypotheses on the Hasse--Weil $L$-functions of cubic threefolds. Previously, Hypothesis $K^*$ was known unconditionally only for $k\leqslant 2$. When the number of variables is small compared with the degree, unconditional results in the direction of $K^*$ are available; see, for example, \cite{BHB2004} and \cite{SW2010}.

Our arithmetic input is the weak form of the conjecture of Bombieri and Lang \cite{Lan1986}, often called the weak Lang conjecture \cite{AV1996,CHM1997}, which has now been proved. Bombieri posed it for surfaces in a lecture at the University of Chicago in 1980; see \cite{DT2015}. Shkredov and Solymosi \cite{SS2021} have applied it to sumsets of squares and higher powers.

\begin{theorem}[Weak Bombieri--Lang over $\mathbb{Q}$]\label{thm:BL}
If $V/\mathbb{Q}$ is a smooth projective geometrically integral variety of positive dimension with big canonical bundle, then $V(\mathbb{Q})$ is contained in a proper Zariski closed subset of $V$.
\end{theorem}

Theorem~\ref{thm:BL} follows from Theorem~C of the manuscript \emph{Vojta's conjecture and strong Bombieri--Lang}, which OpenAI released on 12 December 2026 together with accompanying Lean proof sources \cite{OAI2026}. That theorem concerns projective geometrically integral varieties of general type over finitely generated fields of characteristic zero. In the case in which both of its fields are $\mathbb{Q}$ and its boundary is empty, it provides a proper closed subset $E$ of $V$ such that $V$ has only finitely many rational points outside $E$. Hence $V(\mathbb{Q})$ lies in the union of $E$ and of finitely many points, and this union is a proper closed subset of $V$, because $V$ is irreducible and of positive dimension.

\begin{theorem}\label{thm:main}
Let $k\geqslant 3$ and $d\geqslant 2$ be integers. Then for $P\geqslant 1$ one has
\[
M_k(P)\ll_{k,d}P^{k+2/d}.
\]
Consequently Hypothesis $K^*$ holds for every $k\geqslant 3$.
\end{theorem}

Our proof deduces Theorem~\ref{thm:main} from Theorem~\ref{thm:BL}. It uses Theorem~\ref{thm:BL} only as a qualitative statement, and so the implied constant is ineffective. In the auxiliary results that depend on Theorem~\ref{thm:BL} we state the hypothesis of weak Bombieri--Lang over $\mathbb{Q}$ explicitly, so as to identify the arithmetic input of the argument. By Theorem~\ref{thm:BL} this hypothesis is satisfied. The diagonal solutions $x=y$ of \eqref{equal-sums} alone contribute $\lfloor P\rfloor^k$, so Theorem~\ref{thm:main} is sharp up to the factor $P^{2/d}$. For $k=8$, the choices $d=2$ and $d=3$ give, via \eqref{EM}, the bounds $E_8(X)\ll X^{9/8}$ and $E_8(X)\ll X^{13/12}$. By comparison, Hua's lemma \cite[Lemma~2.5]{Vau1997} gives $E_8(X)\ll_\varepsilon X^{3/2+\varepsilon}$.

\begin{corollary}\label{cor:waring}
For $k\geqslant 3$ one has $G(k)\leqslant 2k+1$ when $k$ is not a power of two, and $G(k)=4k$ when $k$ is a power of two. In particular, one has $G(5)\leqslant 11$ and $G(6)\leqslant 13$, as well as $G(7)\leqslant 15$ and $G(8)=32$. Moreover, these bounds give
\[
\limsup_{k\to\infty}G(k)/k=4.
\]
\end{corollary}

Here $G(k)$ denotes the least $s$ such that every sufficiently large positive integer is the sum of at most $s$ positive integral $k$-th powers. Eighth powers illustrate the role of the local conditions. An eighth power is congruent to $0$ or $1$ modulo $32$. Suppose that an integer congruent to $32$ modulo $256$ is a sum of fewer than $32$ eighth powers. Then all of its roots are even, so it is divisible by $256$, which is impossible. Hence $G(8)\geqslant 32$. The best published upper bound is $G(8)\leqslant 39$ \cite{Woo2016}, and in joint work \cite[Theorem~1.2 and Appendix~F]{DW2026} we show that $G(8)\leqslant 33$. The equality $G(8)=32$ does not depend on \cite{DW2026}.

Alp\"oge has recently announced that he and a collaborator have proved Vojta's conjecture \cite{Voj1987} and, among other results, a qualitative form of the Bombieri--Lang conjecture \cite{Alp2026}. An archive of Lean statements of these results has been released. Alp\"oge's qualitative statement allows number fields both for the variety and for its points, and taking both fields to be $\mathbb{Q}$ gives the statement of Theorem~\ref{thm:BL}.\footnote{The statement is in the file \texttt{BombieriLangConjecture.lean} of the archive \cite{Alp2026}, which ends with the declaration \texttt{theorem statement :\ Statement}. One clause of the proposition \texttt{Statement} asserts the following. Let $V$ be a projective variety of general type and of positive dimension over a number field $k$. Then, for every number field $F\supseteq k$, the set $V(F)$ lies on a hypersurface that does not contain $V$. This is statement~(a) of the entry for the file in \cite{Desc2026}. In the file, general type is defined through valuations of the function field. A variety $V$ as in Theorem~\ref{thm:BL} satisfies that definition: take the algebraically independent ratios of the sections defining a generically finite pluricanonical map of $V$, and note that these sections are regular at the centre of every divisorial valuation, by properness and smoothness.} The manuscript \cite{OAI2026} gives a separate approach, with proofs and accompanying Lean proof sources. Those Lean sources concern the results of \cite{OAI2026}. The deduction of Theorem~\ref{thm:main} and Corollary~\ref{cor:waring} from Theorem~\ref{thm:BL} in this paper has been formalized separately in Lean.\footnote{The relevant files are available at\newline \url{https://github.com/morley988/bombieri-lang-to-warings-problem-classical-lean}.}

In a companion paper \cite{DW2026nf} we extend Theorem~\ref{thm:main} to number fields. The analytic threshold of $2k+1$ variables is the same there, but the local conditions are more varied, and at the powers of two they lead to new phenomena.

\subsection{The method}\label{ss:method}
Put $D=dk-2$. We write a block of $k$ roots as $x=c+L(u)$. Here $L\colon\mathbb{A}^D\to\mathbb{A}^k$ is homogeneous of degree $d$, the $D$ entries of $u$ lie in $[1,P^{1/d}]$, and $c\in\mathbb{Z}^k$ has size $O(P)$. For fixed $(c,n)$, the closure of $\{u:F(c+L(u))=n\}$ in $\mathbb{P}^D$ is a hypersurface of degree $dk$ whose dualizing sheaf is $\mathcal{O}(dk-D-1)=\mathcal{O}(1)$. It has canonical singularities, so it is of general type (\S\ref{sec:lift}). A uniform version of weak Bombieri--Lang (\S\ref{sec:uniform}) bounds its rational points in a fixed open set by a constant. The number of lifts of each block of roots is $\gg P^{D/d}$, while the number of translates $c$ is $O(P^k)$. So outside a fixed hypersurface there are $O(P^{k-D/d})=O(P^{2/d})$ blocks on which $F$ takes a given value (\S\ref{sec:count}). In particular, the pointwise Hypothesis $K$ holds away from a fixed hypersurface (Remark~\ref{rem:K}). Applying the block bound to every choice of $k$ of the $2k$ variables in \eqref{equal-sums} leaves an exceptional set of dimension at most $k-1$. The consequences for Waring's problem are given in \S\ref{sec:waring}.

Work on this paper was conducted while the second author was supported by NSF grant \mbox{DMS-2502625}.

\section{Rational points in families of general type}\label{sec:uniform}

Throughout, varieties are over fields of characteristic zero. For a geometrically integral projective variety we use \emph{general type} in the birational sense: a smooth projective model has big canonical bundle. Degrees refer to the given projective embedding. The following uniformity statement is the only arithmetic input.

\begin{proposition}\label{prop:uniform}
Assume weak Bombieri--Lang over $\mathbb{Q}$. Let $T$ be a geometrically integral variety over $\mathbb{Q}$, and let $\mathcal{Y}\subseteq\mathbb{P}^N\times T$ be a closed subscheme. Let $T_0\subseteq T$ be a dense open subset over which the fibres $\mathcal{Y}_t$ are geometrically integral, of positive dimension and of general type. Let $\mathcal{Y}^\circ$ be the irreducible component of $\mathcal{Y}$ dominating $T$; it is unique because the generic fibre is integral. Then there exist a dense open subset $U\subseteq\mathcal{Y}^\circ$ lying over $T_0$ and a constant $C_0$ such that
\[
\#\bigl(\mathcal{Y}_t(\mathbb{Q})\cap U\bigr)\leqslant C_0\qquad(t\in T(\mathbb{Q})).
\]
In particular, the set $\mathcal{Y}_t\cap U$ is empty when $t\notin T_0$.
\end{proposition}

Statements of this kind go back to the work of Caporaso, Harris and Mazur on uniformity \cite{CHM1997}. Abra\-mo\-vich and Voloch showed, in Theorem~1.5 of \cite{AV1996}, that weak Lang, together with the fibered power conjecture of \cite[\S6]{CHM1997}, gives a uniform bound for the number of rational points in families of varieties all of whose subvarieties are of general type. Abramovich \cite{Abr1997b} later proved the fibered power conjecture. For arbitrary families of varieties of general type, Theorem~1.6 of \cite{AV1996} uses the geometric Lang conjecture to place the exceptional subvarieties in a fixed proper closed subset; see also Hassett \cite{Has1996} for surfaces. The new ingredient here is Lemma~\ref{lem:exceptional}. It shows that only subvarieties of bounded degree that are not of general type need to be removed, and that these lie in a proper closed subset unconditionally. Lemma~\ref{lem:degree} supplies the degree bound. It is in the spirit of \cite{CHM1997}, and we include its short proof.

We use two results of Abramovich. The first is the fibered power theorem \cite[Theorem~0.1]{Abr1997b}. Let $\mathcal{V}\to S$ be a smooth family of positive-dimensional varieties of general type over an irreducible base. Then for some $r\geqslant 1$ the fibre power $\mathcal{V}^r_S$ admits a dominant rational map to a positive-dimensional variety of general type.

The second result concerns the Lang map \cite[Theorem~1.1]{Abr1997a}. Let $X$ be an irreducible variety over a field $k_0$ of characteristic zero. It has a dominant rational map $X\dashrightarrow L(X)$, defined over $k_0$, to a variety of general type. For every field $k_1\supseteq k_0$, each dominant rational map from $X_{k_1}$ to a variety of general type over $k_1$ factors uniquely through it.

\begin{lemma}\label{lem:degree}
Assume the weak Bombieri--Lang conjecture over $\mathbb{Q}$, and let $N$ and $e$ be positive integers. Then there is a number $C_1=C_1(N,e)$ with the following property. Let $V\subseteq\mathbb{P}^N$ be a geometrically integral variety over $\mathbb{Q}$ of positive dimension, of general type and of degree at most $e$. Then there is a form $G$ in $\mathbb{Q}[x_0,\dots,x_N]$, of degree at most $C_1$, that vanishes on $V(\mathbb{Q})$ but not identically on $V$.
\end{lemma}

\begin{proof}
By boundedness, the varieties in question have finitely many Hilbert polynomials. They are therefore parametrized by locally closed subsets of finitely many Hilbert schemes over $\mathbb{Q}$, whose universal families are flat and projective \cite[Ch.~I]{Kol1996}. Let $S$ be such a parameter space, and suppose first that $S$ is geometrically integral. Take a resolution of the generic fibre of the universal family $\mathcal{V}\to S$, spread it out, and shrink $S$, keeping $S$ smooth. We obtain a smooth projective family $\widetilde{\mathcal{V}}\to S$ together with fibrewise birational maps to $\mathcal{V}$. The plurigenera are invariant in smooth projective families, whether or not the fibres are of general type \cite[Corollary~0.3]{Siu2002}; the case of fibres of general type is \cite{Siu1998}. Hence the plurigenera of the fibres of $\widetilde{\mathcal{V}}$ are constant on $S$. So the condition of being of general type is constant on $S$.

If $S$ is irreducible over $\mathbb{Q}$ but geometrically reducible, its rational points lie in the union of the pairwise intersections of its conjugate geometric components. This union is a proper closed subset defined over $\mathbb{Q}$. By noetherian induction it therefore suffices to prove the lemma, with some constant in place of $C_1$, in the following case: the variety $V$ is $\mathcal{V}_s$, where $s$ lies in a dense open subset of a geometrically integral $S$ whose members are of general type.

Since $\widetilde{\mathcal{V}}\to S$ is smooth with geometrically integral fibres, each fibre power $W=\widetilde{\mathcal{V}}{}^r_S$ is integral. By the fibered power theorem there is $r\geqslant 1$ such that $W_{\mathbb{C}}$ admits a dominant rational map to a positive-dimensional variety of general type. The Lang map of $W$ is defined over $\mathbb{Q}$, and by its universal property its target has positive dimension. Weak Bombieri--Lang, applied to a smooth projective model of this target, shows that the rational points of $W$ lie in a proper closed subset. Transport this along the fibrewise birational maps, and add the loci where these maps are not isomorphisms. This gives a proper closed subset $\mathcal{Z}$ of the fibre power $\mathcal{V}^r_S$ that contains all of its rational points.

Over the generic point of $S$ choose a multihomogeneous form $A$, in $r$ blocks of variables with block degrees $m_1,\dots,m_r$, that vanishes on $\mathcal{Z}$ but not identically on the fibre power. Clear denominators and shrink $S$. Then, for each $s\in S(\mathbb{Q})$, the specialization $A_s$ has rational coefficients, vanishes on $V_s(\mathbb{Q})^r$, and does not vanish identically on $V_s^r$. Let $\mathcal{L}_j$ be the space of forms of degree $m_j$ modulo those vanishing on $V_s$. The multihomogeneous forms of block degrees $(m_1,\dots,m_r)$ modulo those vanishing on $V_s^r$ form $\mathcal{L}_1\otimes\dots\otimes\mathcal{L}_r$.

Suppose that, for every $j$, no nonzero element of $\mathcal{L}_j$ vanished on $V_s(\mathbb{Q})$. Then the evaluations at rational points would span each dual space $\mathcal{L}_j^\vee$, so their tensor products would span $(\mathcal{L}_1\otimes\dots\otimes\mathcal{L}_r)^\vee$. But the class of $A_s$ is nonzero and is annihilated by all these tensors. Hence some $\mathcal{L}_j$ contains a nonzero class vanishing on $V_s(\mathbb{Q})$. Any representative is a form of degree at most $\max_jm_j$ with the required property.
\end{proof}

\begin{lemma}\label{lem:exceptional}
Let $V$ be an integral complex projective variety of general type, and let $C\geqslant 1$. The positive-dimensional integral subvarieties of $V$ of degree at most $C$ that are not of general type lie in a proper closed subset of $V$. Moreover, in a projective family $\mathcal{Y}\to T$, the union of all such subvarieties of the fibres $\mathcal{Y}_t$ is a constructible subset of $\mathcal{Y}$.
\end{lemma}

\begin{proof}
The subvarieties in question are parametrized by finitely many relative Hilbert schemes of finite type, and containment in a fibre is a constructible condition. Stratify as in the proof of Lemma~\ref{lem:degree}. The invariance of plurigenera selects finitely many strata whose members are not of general type, and Chevalley's theorem shows that the union of their members is constructible.

It remains to show that no such stratum $S$ has members sweeping out $V$. Suppose otherwise. Let $r>0$ be the dimension of the members and $v=\dim V$, and let $\mathcal{I}=\{(s,y):y\in V_s\}$ be the incidence variety, so that the evaluation map $\mathcal{I}\to V$ is dominant. At a general point $(s,y)$ of $\mathcal{I}$ the differential of the evaluation map is surjective. Its kernel meets the tangent space $T_yV_s$ trivially, so it maps injectively to $T_sS$. Replace $S$ by a general linear section through $s$ of dimension $v-r$ whose tangent space at $s$ is transverse to the image of this kernel, and replace $\mathcal{I}$ by the component of its restriction through $(s,y)$. Then $\dim S=v-r$, and $\mathcal{I}\to V$ is \'etale at $(s,y)$, hence dominant and generically finite.

Let $M$ be a smooth projective model of $\mathcal{I}$ with morphisms to a smooth projective model of $V$ and to a smooth projective model $S'$ of $S$. Since $M$ maps generically finitely onto a variety of general type, the ramification formula shows that $K_M$ is big. Write $mK_M\sim A+E$ with $A$ ample and $E$ effective. A general fibre $F$ of $M\to S'$ is smooth, is birational to a member $V_s$, and is not contained in $E$, while $K_M|_F=K_F$. Thus $mK_F\sim A|_F+E|_F$ is big, so $V_s$ is of general type, a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:uniform}]
Replace $T$ by $T_0$ and $\mathcal{Y}$ by its restriction, shrinking $T_0$ further if necessary. We may then suppose that every fibre is geometrically integral of general type, of dimension $r\geqslant 1$ and of degree at most $e_0$.

Fix $t\in T(\mathbb{Q})$. We construct a finite list of geometrically integral subvarieties of $\mathcal{Y}_t$ whose union contains $\mathcal{Y}_t(\mathbb{Q})$. Start from $\mathcal{Y}_t$ itself, and process each member $W$ as follows.
\begin{itemize}
\item If $W$ is a point, or is positive-dimensional and not of general type, it is terminal.
\item If $W$ is of general type and not defined over $\mathbb{Q}$, choose a conjugate $W^\sigma\ne W$. Then $W(\mathbb{Q})\subseteq W\cap W^\sigma$, and we replace $W$ by the components of $W\cap W^\sigma$.
\item If $W$ is of general type and defined over $\mathbb{Q}$, we replace $W$ by the components of $W\cap\{G=0\}$, with $G$ supplied by Lemma~\ref{lem:degree}.
\end{itemize}
Each step lowers the dimension, so after at most $r$ rounds every member is terminal. By the refined B\'ezout inequality \cite[Example~8.4.6]{Ful1998}, applied to $W\cap W^\sigma$ and to $W\cap\{G=0\}$, the number and the degrees of the terminal members are bounded by a constant $C_0$. This constant depends only on $N$ and $e_0$, on $r$ and on the function $C_1$.

Let $\mathcal{E}\subseteq\mathcal{Y}$ be the union, over all $t\in T$, of the positive-dimensional integral subvarieties of $\mathcal{Y}_t$ of degree at most $C_0$ that are not of general type. By Lemma~\ref{lem:exceptional}, the set $\mathcal{E}$ is constructible, and its part in each fibre $\mathcal{Y}_t$ lies in a proper closed subset of $\mathcal{Y}_t$. This part therefore has dimension at most $r-1$, so that $\dim\mathcal{E}\leqslant\dim T+r-1$. Since $\mathcal{E}$ is constructible, its closure $\overline{\mathcal{E}}$ has the same dimension, which is less than $\dim\mathcal{Y}^\circ$. Since $\mathcal{E}$ is invariant under $\mathrm{Aut}(\mathbb{C}/\mathbb{Q})$, so is $\overline{\mathcal{E}}$, which is therefore defined over $\mathbb{Q}$.

Put $U=\mathcal{Y}^\circ\setminus\overline{\mathcal{E}}$. This is an open subset of the original component $\mathcal{Y}^\circ$, and it lies over $T_0$. For $t\in T_0(\mathbb{Q})$, the rational points of $\mathcal{Y}_t$ lying in $U$ are among the zero-dimensional terminal members, of which there are at most $C_0$. For $t\notin T_0$ there are none.
\end{proof}

\begin{remark}\label{rem:fields}
The field $\mathbb{Q}$ plays no special role in this section. Let $K$ be a number field, embedded in $\mathbb{C}$. Theorem~C of \cite{OAI2026} applies over $K$, and the argument given after the statement of Theorem~\ref{thm:BL} shows that the statement of Theorem~\ref{thm:BL} holds with $K$ in place of $\mathbb{Q}$. Then Proposition~\ref{prop:uniform} and Lemma~\ref{lem:degree} hold with $K$ in place of $\mathbb{Q}$, and with the same proofs. In those proofs one takes Hilbert schemes over $K$, conjugates under $\mathrm{Gal}(\overline{K}/K)$ and the group $\mathrm{Aut}(\mathbb{C}/K)$, while the Lang map of a variety over $K$ is defined over $K$. This is used in \cite{DW2026nf}.
\end{remark}

\section{The lifted hypersurfaces}\label{sec:lift}

Fix integers $k\geqslant 3$ and $d\geqslant 2$, and a diagonal form $F(x)=\sum_{i=1}^ka_ix_i^k$ with $a_i\in\mathbb{Q}^\times$. Signs of both kinds occur when we select blocks of variables from \eqref{equal-sums}. The projective hypersurface $\Gamma=\{F=0\}\subseteq\mathbb{P}^{k-1}$ is smooth. Put
\[
D=dk-2 .
\]
Choose a matrix $B=(b_{ih})\in\mathbb{Z}^{k\times D}$ with columns $b_1,\dots,b_D$ such that the following hold.
\begin{enumerate}
\item[(B1)] Any $k$ of the columns are linearly independent.
\item[(B2)] Let $J\subseteq\{1,\dots,D\}$ with $1\leqslant|J|<k$. Then the projective linear space $\mathbb{P}(S_J)$ spanned by the columns $b_h$ $(h\in J)$ meets $\Gamma$ transversally; that is, the intersection $\mathbb{P}(S_J)\cap\Gamma$ is smooth of codimension one in $\mathbb{P}(S_J)$. In particular, one has $F(b_h)\ne 0$ for every $h$.
\end{enumerate}
Each condition defines a nonempty Zariski open subset of $\mathbb{A}^{kD}$, by Bertini's theorem in the case of (B2), so such integral matrices exist. An explicit choice is given in Remark~\ref{rem:explicit}. Define $L=(L_1,\dots,L_k)$ by
\[
L_i(u)=\sum_{h=1}^Db_{ih}u_h^d .
\]
For $(c,n)\in\mathbb{A}^k\times\mathbb{A}^1$ consider the hypersurface of degree $dk$
\begin{equation}\label{Ycn}
Y_{c,n}=\bigl\{[u:w]\in\mathbb{P}^D: F\bigl(L(u)+cw^d\bigr)=nw^{dk}\bigr\}.
\end{equation}
By adjunction its dualizing sheaf is $\mathcal{O}_{Y_{c,n}}(dk-D-1)=\mathcal{O}_{Y_{c,n}}(1)$.

\begin{proposition}\label{prop:gentype}
There is a dense open subset $T_0$ of $\mathbb{A}^{k+1}$, defined over $\mathbb{Q}$ and contained in $\{n\ne 0\}$, such that for $(c,n)\in T_0$ the hypersurface $Y_{c,n}$ is normal and geometrically integral, and has canonical singularities. In particular, the variety $Y_{c,n}$ is of general type.
\end{proposition}

\begin{proof}
We work over $\mathbb{C}$; the conclusions are therefore geometric. We write
\[
G(u,w)=F\bigl(L(u)+cw^d\bigr)-nw^{dk}\quad\text{and}\quad J(u)=\{h:u_h\ne 0\}.
\]

\emph{The affine part.} By (B1) the map $L$ is surjective, so the morphism from $\mathbb{A}^{k+D}$ to $\mathbb{A}^{k+1}$ given by
\[
(c,u)\mapsto\bigl(c,F(L(u)+c)\bigr)
\]
is dominant. By generic smoothness it is smooth over a dense open subset of $\mathbb{A}^{k+1}$. The morphism is defined over $\mathbb{Q}$. So the closed set of points of $\mathbb{A}^{k+D}$ at which it is not smooth is defined over $\mathbb{Q}$, and so is the closure of the image of this set. Let $T_1$ be the complement of this closure, which is open and dense. For $(c,n)\in T_1$ the chart $w\ne 0$ of $Y_{c,n}$ is smooth. Put $T_0=T_1\cap\{n\ne 0\}$, and let $(c,n)\in T_0$.

\emph{Points at infinity off $Z$.} Let $[u:0]\in Y_{c,n}$ and put $z=L(u)$, so that $F(z)=0$. Since $d\geqslant 2$, the derivative $\partial G/\partial w$ vanishes at $w=0$, while there
\[
\frac{\partial G}{\partial u_h}=d\,u_h^{d-1}\langle\nabla F(z),b_h\rangle .
\]
Suppose that $z\ne 0$. If $|J(u)|\geqslant k$, then the columns indexed by $J(u)$ span $\mathbb{C}^k$ and $\nabla F(z)\ne 0$, so some $h\in J(u)$ has $\langle\nabla F(z),b_h\rangle\ne 0$. If $|J(u)|<k$, then $z$ lies in the span $S_{J(u)}$. The transversality in (B2) says precisely that $\nabla F(z)$ does not vanish on $S_{J(u)}$. (The case $|J(u)|=1$ cannot occur, since $F(b_h)\ne 0$.) In either case $Y_{c,n}$ is smooth at $[u:0]$.

\emph{The locus $Z$.} The remaining points form the closed subset $Z$ defined by the equations $w=0$ and $L_1(u)=\dots=L_k(u)=0$. If $u\ne 0$ and $L(u)=0$, then $|J(u)|\geqslant k+1$ by (B1). So the differentials $\mathrm{d}L_1,\dots,\mathrm{d}L_k$ are independent at $u$; they annihilate the radial direction and descend to a projective chart. Thus $Z$ is smooth of codimension $k+1$ in $\mathbb{P}^D$, and hence of codimension $k\geqslant 3$ in $Y_{c,n}$. As $\mathrm{Sing}(Y_{c,n})\subseteq Z$, Serre's criterion shows that the hypersurface $Y_{c,n}$ is normal. Being connected, it is integral.

\emph{The singularity along $Z$.} Let $\widehat Y\subseteq\mathbb{A}^{D+1}$ be the affine cone over $Y_{c,n}$, and consider the morphism $\Phi\colon\mathbb{A}^{D+1}\to\mathbb{A}^{k+1}$ given by
\[
\Phi(u,w)=\bigl(L(u)+cw^d,\,w\bigr),
\]
so that $\widehat Y=\Phi^{-1}(\widehat{\mathcal{S}})$ with $\widehat{\mathcal{S}}=\{(z,w):F(z)=nw^{dk}\}$. At a point $(u,0)$ with $u\ne 0$ and $L(u)=0$, the differential of $\Phi$ is surjective. So $\Phi$ is smooth there, and near $(u,0)$ the variety $\widehat Y$ is smoothly equivalent to $\widehat{\mathcal{S}}$ near the origin. Since $\widehat Y\setminus\{0\}\to Y_{c,n}$ is a $\mathbb{G}_m$-bundle, it suffices to show that $\widehat{\mathcal{S}}$ has a canonical singularity at the origin.

The polynomial $F(z)-nw^{dk}$ is quasi-homogeneous of degree $dk$ for the weights $d,\dots,d,1$ on $z_1,\dots,z_k,w$. Let $\pi\colon\widetilde A\to\mathbb{A}^{k+1}$ be the weighted blow-up with these weights. Its exceptional divisor is $E\cong\mathbb{P}(d,\dots,d,1)$, and $K_{\widetilde A}=\pi^*K_{\mathbb{A}^{k+1}}+(dk+1-1)E$. The strict transform $\widetilde{\mathcal{S}}$ of $\widehat{\mathcal{S}}$ equals $\pi^*\widehat{\mathcal{S}}-dkE$, and adjunction gives
\[
K_{\widetilde{\mathcal{S}}}=\pi^*K_{\widehat{\mathcal{S}}}+(dk-dk)E|_{\widetilde{\mathcal{S}}}=\pi^*K_{\widehat{\mathcal{S}}}.
\]
In the chart of $\widetilde A$ in which $z_{i_0}$ dominates, one has $z_{i_0}=t^d$ and $w=t\bar w$, and $z_j=t^d\bar z_j$ for $j\ne i_0$. In this chart the strict transform $\widetilde{\mathcal{S}}$ is the quotient by $\mu_d$ of
\[
\{F(\bar z)=n\bar w^{dk}\ \text{and}\ \bar z_{i_0}=1\}\times\mathbb{A}^1,
\]
where $t$ is the coordinate on $\mathbb{A}^1$. This product is smooth because $\Gamma$ is smooth and $n\ne 0$. A generator $\zeta$ of $\mu_d$ acts on it by $(t,\bar w)\mapsto(\zeta t,\zeta^{-1}\bar w)$, and it fixes the coordinates $\bar z_j$. The fixed locus $\{t=\bar w=0\}$ has codimension two, so that $\mu_d$ acts freely in codimension one. Hence $\widetilde{\mathcal{S}}$ has only cyclic quotient singularities in this chart, transversally of type $A_{d-1}$, and it is klt \cite[Prop.~5.20]{KM1998}. In the chart in which $w$ dominates, the strict transform is $\{F(\bar z)=n\}\times\mathbb{A}^1$, which is smooth. Since $\pi$ is crepant, the variety $\widehat{\mathcal{S}}$ is klt, and being Gorenstein it has canonical singularities. (Equivalently, the isolated quasi-homogeneous singularity $F(z)=nw^{dk}$ is rational because $dk+1>dk$; see \cite{Fle1981,Wat1983}.)

Hence $Y_{c,n}$ has canonical singularities. If $\rho\colon\widetilde Y\to Y_{c,n}$ is a resolution, then
\[
\rho_*\mathcal{O}(mK_{\widetilde Y})=\mathcal{O}_{Y_{c,n}}(m)\qquad(m\geqslant 1),
\]
so that $K_{\widetilde Y}$ is big.
\end{proof}

\begin{remark}
Alternatively, the transverse cone $F(z)=nw^{dk}$ can be resolved by $d$ successive ordinary blow-ups of its singular locus. Each is crepant, because the multiplicity $k$ of the equation equals the codimension $k+1$ of the centre minus one. For the quadratic construction in degree eight, the variety $Y_{c,n}$ is a hypersurface of degree $16$ in $\mathbb{P}^{14}$, and the locus $Z$ is a smooth five-dimensional intersection of eight quadrics in $\mathbb{P}^{13}$.
\end{remark}

\begin{remark}\label{rem:explicit}
Let $p>D$ be a prime at which $k$ and the $a_i$ are units, and put $b_{ih}=(ph)^{i-1}$. Condition (B1) holds because the Vandermonde determinants in the distinct numbers $ph$ are nonzero. For (B2), let $J$ have $r<k$ elements. The Vandermonde matrix $(h^{i-1})_{i\leqslant r,\,h\in J}$ lies in $\mathrm{GL}_r(\mathbb{Z}_p)$. So the first $r$ coordinates $z_1,\dots,z_r$ are coordinates on $S_J\otimes\mathbb{Q}_p$, and for $i>r$ one has $z_i=\sum_{j\leqslant r}p^{\,i-j}c_{ij}z_j$ with $c_{ij}\in\mathbb{Z}_p$. Hence
\[
F|_{S_J}\equiv\sum_{j\leqslant r}a_jz_j^k\pmod p .
\]
For $r\geqslant 2$ this reduction defines a smooth hypersurface over $\overline{\mathbb{F}}_p$, because $p\nmid k$. The singular locus of the restricted form is proper over $\mathbb{Z}_p$, so $\mathbb{P}(S_J)\cap\Gamma$ is smooth. For $r=1$ one has $F(b_h)\equiv a_1$ modulo $p$.
\end{remark}

\begin{remark}\label{rem:forms}
The proof of Proposition~\ref{prop:gentype} uses only the smoothness of $\Gamma$. Proposition~\ref{prop:gentype} and Lemma~\ref{lem:block} below therefore hold for any form $F\in\mathbb{Q}[x_1,\dots,x_k]$ of degree $k$ for which $\{F=0\}$ is smooth. For instance, in the chart in which $z_{i_0}$ dominates, consider a singular point of the variety defined by the equations $F(\bar z)=n\bar w^{dk}$ and $\bar z_{i_0}=1$. It would have $\bar w=0$ and $\partial F/\partial z_j=0$ for $j\ne i_0$, hence $\partial F/\partial z_{i_0}=0$ by Euler's identity. This would give a singular point of $\Gamma$. Apart from Remark~\ref{rem:explicit}, diagonality is used only in Theorem~\ref{thm:critical}. Likewise the coefficients of $F$ may lie in any subfield $K$ of $\mathbb{C}$. The proof of Proposition~\ref{prop:gentype} applies without change, and the open set $T_0$ is then defined over $K$.
\end{remark}

\section{Integral translates and the critical mean}\label{sec:count}

\begin{lemma}\label{lem:block}
Assume weak Bombieri--Lang over $\mathbb{Q}$. With $F$ and $d$ as in \S\ref{sec:lift}, there is a nonzero polynomial $H\in\mathbb{Q}[x_1,\dots,x_k]$, depending only on $F$ and $d$, such that
\[
\#\{x\in\mathbb{Z}^k\cap[-P,P]^k:\ F(x)=n\ \text{and}\ H(x)\ne 0\}\ll_{F,d}P^{2/d}
\]
uniformly for $n\in\mathbb{Q}$ and $P\geqslant 1$. Moreover, the polynomial $H$ vanishes on $\{F=0\}$.
\end{lemma}

\begin{proof}
Let $\mathcal{Y}\subseteq\mathbb{P}^D\times\mathbb{A}^{k+1}$ be the family \eqref{Ycn}. Let $T_0\subseteq\{n\ne 0\}$ be the dense open subset of $\mathbb{A}^{k+1}$, defined over $\mathbb{Q}$, given by Proposition~\ref{prop:gentype}. The chart $w\ne 0$ of $\mathcal{Y}$ is the graph of $(c,u)\mapsto(c,F(L(u)+c))$, hence isomorphic to $\mathbb{A}^{k+D}$. Every component of the hypersurface $\mathcal{Y}$ has dimension $D+k$, while its part at infinity has dimension $D+k-1$. So this chart is dense, and $\mathcal{Y}=\mathcal{Y}^\circ$ is irreducible. By Propositions~\ref{prop:uniform} and \ref{prop:gentype}, there are a dense open subset $U\subseteq\mathcal{Y}$ lying over $T_0$ and a constant $C_0$ such that $\#(Y_{c,n}(\mathbb{Q})\cap U)\leqslant C_0$ for every rational pair $(c,n)$.

Choose a nonzero polynomial $g\in\mathbb{Q}[c,u]$ vanishing on the complement of $U$ in the chart $w\ne 0$. The substitution $c=x-L(u)$ is an automorphism of $\mathbb{A}^{k+D}$, so
\[
g(x-L(u),u)=\sum_\mu H_\mu(x)u^\mu
\]
is a nonzero polynomial. Take for $H$ any nonzero coefficient $H_\mu$, and let $\beta$ be the total degree of $g(x-L(u),u)$ in $u$. If $F(x)=0$, then every point $(x-L(u),u)$ lies over $n=0$, hence outside $U$. So $g(x-L(u),u)$ vanishes identically in $u$, and $H(x)=0$.

Let $\mathcal{X}$ be the set being counted, and put $Q=\lfloor P^{1/d}\rfloor$; we may suppose that $Q\geqslant 2\beta$. For $x\in\mathcal{X}$, the polynomial $u\mapsto g(x-L(u),u)$ is nonzero of degree at most $\beta$. So it vanishes at no more than $\beta Q^{D-1}$ points of $\{1,\dots,Q\}^D$, and at least $Q^D/2$ points $u$ in this box satisfy $(x-L(u),u)\in U$. For each such pair put $c=x-L(u)$. Then $c\in\mathbb{Z}^k$ and $\|c\|_\infty\ll_{F,d}P$. Moreover, the vector $u$ gives a rational point of $Y_{c,n}$ lying in $U$, and there are at most $C_0$ such points for each $c$. The pair $(c,u)$ determines $x$. Counting pairs in two ways, we obtain
\[
\tfrac12Q^D\,\#\mathcal{X}\leqslant C_0\cdot\#\{c\in\mathbb{Z}^k:\|c\|_\infty\ll P\}\ll P^k .
\]
Since $D/d=k-2/d$, this gives $\#\mathcal{X}\ll P^{2/d}$, the bounded range of $P$ being absorbed into the implied constant.
\end{proof}

\begin{remark}\label{rem:K}
For positive integers with $x_1^k+\dots+x_k^k=n$ one has $x_i\leqslant n^{1/k}$. Apply Lemma~\ref{lem:block} to $F(x)=x_1^k+\dots+x_k^k$, with $P=n^{1/k}$ and $d\geqslant 2/(k\varepsilon)$. By Theorem~\ref{thm:BL}, for each $\varepsilon>0$ there is then a nonzero polynomial $H_\varepsilon$ with
\[
\#\{x\in\mathbb{N}^k:\ x_1^k+\dots+x_k^k=n\ \text{and}\ H_\varepsilon(x)\ne 0\}\ll_{k,\varepsilon}n^\varepsilon .
\]
Thus the pointwise Hypothesis $K$ holds away from a fixed hypersurface. Mahler's counterexamples for $k=3$ \cite{Mah1936} come from a polynomial identity, so the representations they produce lie on a fixed surface. For $\varepsilon<1/12$, all but $O(n^\varepsilon)$ of them must lie in $\{H_\varepsilon=0\}$. This explains why the method yields $K^*$ rather than $K$.
\end{remark}

\begin{theorem}\label{thm:critical}
Let $k\geqslant 3$ and $d\geqslant 2$, and let $a_1,\dots,a_{2k}\in\mathbb{Q}^\times$. Then
\[
\#\Bigl\{z\in\mathbb{Z}^{2k}\cap[-P,P]^{2k}:\ \sum_{i=1}^{2k}a_iz_i^k=n\Bigr\}\ll_{a,k,d}P^{k+2/d}
\]
uniformly for $n\in\mathbb{Q}$ and $P\geqslant 1$.
\end{theorem}

\begin{proof}
For each $k$-element subset $J\subseteq\{1,\dots,2k\}$ let $H_J$ be the polynomial supplied by Lemma~\ref{lem:block} for the coefficients $(a_i)_{i\in J}$, whose hypothesis of weak Bombieri--Lang holds by Theorem~\ref{thm:BL}. Solutions with $H_J(z_J)\ne 0$ are counted as follows. Choose the $k$ complementary coordinates in $O(P^k)$ ways; this fixes the level $n-\sum_{i\notin J}a_iz_i^k$ of $\sum_{i\in J}a_iz_i^k$. Then apply Lemma~\ref{lem:block}. This contributes $O(P^{k+2/d})$ for each $J$.

It remains to count the integral points of $W=\{z\in\mathbb{A}^{2k}:H_J(z_J)=0\text{ for all }J\}$, without imposing the equation. On each irreducible component of $W$, every $k$ of the coordinate functions are algebraically dependent. Since the coordinate functions generate the function field, every component has dimension at most $k-1$. A fixed affine variety of dimension $r$ has $O(P^r)$ integral points in $[-P,P]^{2k}$. Indeed, integral matrices are Zariski dense, so each component has a linear projection with integral coefficients to an affine space of its own dimension that is finite on it. The image of the box contains $O(P^r)$ integral points, and the fibres have bounded cardinality by B\'ezout's theorem. Thus $W$ contributes $O(P^{k-1})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $n=0$ and the coefficients $+1$ and $-1$ each $k$ times in Theorem~\ref{thm:critical}, and restrict to the positive box. This gives $M_k(P)\ll P^{k+2/d}$. Given $\varepsilon>0$, choose $d>2/\varepsilon$ and apply \eqref{EM} to obtain $K^*$.
\end{proof}

The use of every $k$-element subset in the proof of Theorem~\ref{thm:critical} is essential. For example, consider a component of dimension $k$ on which the two blocks of \eqref{equal-sums} are permutations of each other. On it some $k$ coordinates remain algebraically independent, and the first count covers a dense open subset of each such permutation plane.

\section{Waring's problem}\label{sec:waring}

Let $\Gamma_0(k)$ be the least $s$ such that, for every prime $p$, every $p$-adic integer is a sum of $s$ $k$-th powers of $p$-adic integers, at least one of which is a unit. This is the notation of \cite{VW2002}; the number $\Gamma_0(k)$ coincides with the number $\Gamma(k)$ of Hardy and Littlewood \cite[\S8]{VW2002}. Under Hypothesis $K^*$ one has
\begin{equation}\label{GGamma}
G(k)\leqslant\max\{2k+1,\Gamma_0(k)\};
\end{equation}
see \cite[(17.3)]{VW2002}. We sketch the deduction from Theorem~\ref{thm:main}, which shows that a fixed $d$ suffices for each $s>2k$.

\begin{proof}[Proof of \eqref{GGamma}]
Let $s\geqslant\max\{2k+1,\Gamma_0(k)\}$, take $P=n^{1/k}$, write $f(\alpha)=f_k(\alpha;P)$, and fix $0<\delta<1/3$. Let $\mathfrak{M}$ be the set of $\alpha\in[0,1)$ such that $|q\alpha-a|\leqslant P^{\delta-k}$ for some integers $a$ and $q$ with $0\leqslant a\leqslant q\leqslant P^\delta$ and $q\geqslant 1$, and with $(a,q)=1$. Put $\mathfrak{m}=[0,1)\setminus\mathfrak{M}$. For $\alpha\in\mathfrak{m}$, Dirichlet's theorem gives integers $a$ and $q$ with $1\leqslant q\leqslant P^{k-\delta}$ and $(a,q)=1$ for which $|q\alpha-a|\leqslant P^{\delta-k}$, and necessarily $q>P^\delta$. Weyl's inequality \cite[Lemma~2.4]{Vau1997} then gives $\sup_{\mathfrak{m}}|f|\ll_{k,\delta}P^{1-\sigma}$ with $\sigma=2^{-k}\delta$. Choose $d$, in terms of $s$ and $\delta$, with $2/d<(s-2k)\sigma$. Theorem~\ref{thm:main} then gives
\[
\int_{\mathfrak{m}}|f(\alpha)|^s\,\mathrm{d}\alpha\leqslant\Bigl(\sup_{\mathfrak{m}}|f|\Bigr)^{s-2k}M_k(P)\ll P^{s-k-(s-2k)\sigma+2/d}=o(P^{s-k}).
\]

On the arc about $a/q$ write $\alpha=a/q+\beta$, and put $S(q,a)=\sum_{x=1}^qe(ax^k/q)$ and $v(\beta)=\int_0^Pe(\beta\gamma^k)\,\mathrm{d}\gamma$. By \cite[Theorem~4.1]{Vau1997}, one has
\[
f(\alpha)=q^{-1}S(q,a)v(\beta)+O\bigl(q^{1/2+\varepsilon}(1+P^k|\beta|)^{1/2}\bigr),
\]
and the error term is $O(P^{\delta+\varepsilon})$ on $\mathfrak{M}$. Since $\mathfrak{M}$ has measure $O(P^{2\delta-k})$, replacing $f(\alpha)^s$ by $(q^{-1}S(q,a)v(\beta))^s$ changes the integral over $\mathfrak{M}$ by
\[
O(P^{s-k-1+3\delta+\varepsilon})=o(P^{s-k});
\]
this is where $\delta<1/3$ is used. We also have the bounds $q^{-1}|S(q,a)|\ll q^{-1/k+\varepsilon}$ and $|v(\beta)|\ll P(1+P^k|\beta|)^{-1/k}$. For $s\geqslant 2k+1$ they give the asymptotic formula
\[
r_{s,k}(n)=\frac{\Gamma(1+1/k)^s}{\Gamma(s/k)}\,\mathfrak{S}_{s,k}(n)\,n^{s/k-1}+o(n^{s/k-1}),
\]
with the singular series $\mathfrak{S}_{s,k}(n)$ absolutely convergent \cite[Chs.~2, 4]{Vau1997}. Hardy and Littlewood's local theory gives $\mathfrak{S}_{s,k}(n)\gg_{k,s}1$ for $s\geqslant\max\{\Gamma_0(k),4\}$ \cite[\S8]{VW2002}, whence $r_{s,k}(n)>0$ for large $n$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:waring}]
One has $\Gamma_0(k)\leqslant 2k$ for $k\geqslant 3$ not a power of two, and $\Gamma_0(k)=4k$ when $k\geqslant 4$ is a power of two \cite[\S8]{VW2002}. The upper bounds therefore follow from \eqref{GGamma}.

For the lower bounds, let $k=2^\tau\geqslant 8$. Repeated squaring gives $x^k\equiv 1$ modulo $4k$ for odd $x$, while an even $k$-th power is divisible by $2^k$, and $2^k>4k$. Let $n$ be congruent to $4k$ modulo $2^k$, and suppose that $n$ is a sum of fewer than $4k$ positive $k$-th powers. The number of odd roots is then divisible by $4k$, hence zero. But then $2^k\mid n$, which is false. Thus $G(k)\geqslant 4k$.

For $k=4$, suppose that $16^b\cdot 31$ is a sum of at most fifteen biquadrates. By parity this descends to a representation of $31$, which requires sixteen. Thus $G(4)\geqslant 16$, and $G(4)=16$ by Davenport's theorem \cite{Dav1939}. The limit superior is attained along the powers of two, since $G(k)\leqslant 2k+1$ otherwise.
\end{proof}

\subsection*{Acknowledgement}
We thank the engineers and mathematicians at OpenAI and Anthropic, in particular Levent Alp\"oge, for their contributions to mathematics.

\subsection*{Statement on the use of artificial intelligence}
The first author used OpenAI's Astra 6.2 for mathematical exploration, checking references and preparing the exposition. The second author used Claude (Anthropic) to prepare the simplified and revised versions. A Lean formalization of the deduction from weak Bombieri--Lang to Hypothesis $K^*$ and its consequences for Waring's problem has been completed; see \S\ref{s:intro}. The account of \cite[Theorem~C]{OAI2026} that is given after Theorem~\ref{thm:BL}, and the deduction of Theorem~\ref{thm:BL} from that theorem, are taken from an editorial supplement to a referee report on a related manuscript of the authors. That supplement compared Theorem~C of \cite{OAI2026} with the form of weak Bombieri--Lang used here, and it inspected part of the accompanying Lean sources without rebuilding them. Claude did not consult \cite{OAI2026} directly.

\bibliographystyle{amsbracket}

\end{document}